\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage[margin=1.1in]{geometry}
\usepackage{url}
\usepackage{hyperref}
\pdftrailerid{}
\hypersetup{pdftitle={The largest 1-system of curves on the closed surface of genus 3},pdfauthor={Yao Xu},colorlinks=true,linkcolor=blue!50!black,citecolor=green!40!black,urlcolor=blue!50!black}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{computation}[theorem]{Computation}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\numberwithin{equation}{section}

\DeclareMathOperator{\Mod}{Mod}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\Sp}{Sp}

\newcommand{\FF}{\mathbb{F}_2}
\newcommand{\ZZ}{\mathbb{Z}}

\newcommand{\cT}{\mathcal{T}}
\newcommand{\code}[1]{{\small\nolinkurl{#1}}}

\title[The largest $1$-system on the closed surface of genus $3$]{The largest $1$-system of curves on the closed surface of genus $3$}
\author{Yao Xu}
\address{ORCID: \url{https://orcid.org/0009-0002-9474-642X}}
\subjclass[2020]{Primary 57K20; Secondary 05C10, 57M15, 68R10}
\keywords{simple closed curves, $1$-system, geometric intersection number, mapping class group, computer-assisted proof}

\begin{document}

\begin{abstract}
We prove that at most $33$ pairwise non-isotopic essential simple closed curves on the closed orientable surface of genus $3$ can pairwise intersect at most once.
Zhai constructed a system of $33$ such curves and left open whether it is the largest; the best upper bound known before was $126$, due to Malestein, Rivin and Theran.
We also show that the system of $33$ curves is unique up to orientation-preserving homeomorphism, and that its stabilizer in the mapping class group is isomorphic to the symmetric group $S_4$.
The proof is computer-assisted.
Intersection numbers modulo $2$ force a large system to contain one of finitely many configurations of six curves that cut the surface into discs, and an exact enumeration of the ways in which the other curves of the system can cross these six shows that there are at most $27$ other curves.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Results}
Let $S$ be a closed orientable surface of genus $g$. A \emph{$k$-system} on $S$ is a set of pairwise non-isotopic essential simple closed curves on $S$, any two of which have geometric intersection number at most $k$; we always regard the curves up to isotopy.
Juvan, Malni\v{c} and Mohar \cite{JMM96} introduced $k$-systems and showed that their size is bounded in terms of $g$ and $k$. The question of how large a $1$-system can be goes back to their work, and it was raised again by Farb and Leininger \cite[Question~1]{MRT14}; it is Problem~2.12(b) of the problem list \cite{K3}. We write $N(1,g)$ for the largest size of a $1$-system in genus $g$.
Malestein, Rivin and Theran gave a lower bound quadratic in $g$ \cite[Theorem~1.1]{MRT14}. Upper bounds were improved by Przytycki \cite{Prz15}, Aougab, Biringer and Gaster \cite{ABG19} and Greene \cite{Gre19}, and Aougab and Gaster \cite{AG26} have proved an upper bound quadratic in $g$, so that $N(1,g)$ is known up to a constant factor.
Before this work, exact values were known only in genera $1$ and $2$: $N(1,1)=3$, and $N(1,2)=12$ by Malestein, Rivin and Theran \cite[Theorem~1.3]{MRT14}.

In genus $3$, Malestein, Rivin and Theran proved $N(1,3)\le 2\cdot(2^6-1)=126$ \cite[Theorem~1.1]{MRT14}. Zhai \cite[Theorem~2.2]{Zha25} constructed a $1$-system of $33$ curves on the surface of genus $3$ and proved that it is saturated, that is, not contained in a larger $1$-system; according to Zhai, the system was first found by Leininger and Przytycki in 2011.
Zhai left open whether $N(1,3)=33$ and suggested a route towards a proof \cite[Section~3]{Zha25}; the maximum size of a $1$-system in genus $3$ is also Question~2 of Aougab and Gaster \cite{AG26}. We answer this question.

\begin{theorem}\label{thm:main}
Let $S$ be the closed orientable surface of genus $3$. Every $1$-system on $S$ has at most $33$ curves. Hence $N(1,3)=33$.
\end{theorem}

\begin{theorem}\label{thm:unique}
Any two $1$-systems of $33$ curves on $S$ differ by an orientation-preserving homeomorphism of $S$.
The stabilizer of such a system $X$ in the mapping class group $\Mod(S)$ of orientation-preserving mapping classes is isomorphic to $S_4$. It acts on $X$ with orbits of sizes $3$, $6$, $12$ and $12$, and the orbit of size $6$ consists of six pairwise disjoint curves.
\end{theorem}

In particular every $1$-system of $33$ curves is a copy of the system of Leininger, Przytycki and Zhai, and it contains a pants decomposition, the orbit of size $6$; this answers Question~7 of \cite{AG26} in genus $3$.
Zhai builds the system from the six curves of a pants decomposition and orbits of a group $A_4$ of orientation-preserving symmetries of $S$; the stabilizer in $\Mod(S)$ is twice as large.

Both theorems are proved with the help of a computer. The computations are exact and combinatorial; Section~\ref{sec:comp} lists them and the checks applied to the programs.

\subsection{Outline}
Let $X$ be a $1$-system on $S$ with at least $33$ curves.
For two simple closed curves the geometric intersection number and the mod~$2$ intersection number of their homology classes agree modulo $2$; for curves of a $1$-system they are therefore equal.
In Section~\ref{sec:hom} we use this to show that the curves of $X$ are non-separating, that at most two of them share a class in $H_1(S;\FF)\cong\FF^6$, and that two different classes, each carried by two curves, pair to $1$. So $X$ has at least $26$ distinct classes.

The main tool is a finite model, set up in Section~\ref{sec:model}. Suppose that $X$ contains a \emph{filling base} $B$, a set of curves whose union cuts $S$ into discs. The combinatorial type of $(S,B)$ is one of finitely many ribbon types. Every other curve of $X$ crosses each curve of $B$ at most once, so it is described by one of finitely many sequences of arcs in the discs, and two such curves meet at least as often as their arcs are forced to cross. This gives an explicit finite graph $G_\tau$ for each ribbon type $\tau$ of $B$, with $\lvert X\rvert\le\lvert B\rvert+\omega(G_\tau)$, where $\omega$ is the clique number.

Sections~\ref{sec:span} and~\ref{sec:hyper} find a filling base of six curves in $X$, according to whether the classes of $X$ span $H_1(S;\FF)$ or a hyperplane. In the first case a computation with subsets of $\FF^6$ shows that the classes contain a basis whose pairing matrix is one of four given matrices. In the second case the hyperplane is $v^\perp$ for some $v\neq0$, five curves of $X$ cut out an annulus whose core has class $v$, and the annulus is crossed by a sixth curve of $X$.
Altogether $1177$ ribbon types of filling bases of six curves arise, and for each of them the clique number of $G_\tau$ is at most $27$. This proves Theorem~\ref{thm:main} (Section~\ref{sec:proof}).
For Theorem~\ref{thm:unique} (Section~\ref{sec:unique}) we show that every system of $33$ curves contains a chain of six curves, and compare all $3056$ cliques of size $27$ in the graph of the chain with an explicit system of $33$ curves.

\subsection{Conventions}
Throughout, $S$ is the closed oriented surface of genus $3$, and \emph{curve} means essential simple closed curve. We write $i(a,b)$ for the geometric intersection number, $V=H_1(S;\FF)$, $[a]\in V$ for the class of a curve $a$, and $x\cdot y$ for the intersection form on $V$, a non-degenerate alternating form. For oriented curves $a,b$ we write $\hat\imath(a,b)\in\ZZ$ for the algebraic intersection number.
A set $B$ of curves \emph{fills} $S$ if, after isotopy, the complement of their union is a union of open discs.
A \emph{chain} of length $n$ is a sequence of curves $c_1,\dots,c_n$ with $i(c_k,c_{k+1})=1$ and $i(c_k,c_l)=0$ for $\lvert k-l\rvert\ge2$.
The \emph{intersection graph} of a set of curves has an edge between two curves if they intersect.

\section{Homology classes}\label{sec:hom}

We use the following standard facts. For curves $a,b$ in transverse position the number of intersection points is congruent to $[a]\cdot[b]$ modulo $2$, and so is $i(a,b)$:
\begin{equation}\label{eq:parity}
  i(a,b)\equiv [a]\cdot[b]\pmod 2 .
\end{equation}
A curve $a$ is separating if and only if $[a]=0$.
At most $3g-3=6$ curves are pairwise disjoint and pairwise non-isotopic \cite[Theorem~5.1]{MRT14}.
If $m$ pairwise disjoint curves have classes spanning a subspace of dimension $r$, then their complement has $m-r+1$ components. (The boundaries of the components span the kernel of the map $\FF^m\to V$; the only relation among the $p$ boundaries is that their sum is $0$, because $S$ is connected, so $m-r=p-1$.)

Let $X$ be a $1$-system. By \eqref{eq:parity}, two curves of $X$ intersect if and only if their classes pair to $1$.

\begin{lemma}[{\cite[Proposition~4.1]{MRT14}}]\label{lem:two}
At most $g-1=2$ curves of a $1$-system have the same non-zero class in $V$.
\end{lemma}

We call a class of $V$ \emph{doubled} if two curves of $X$ have this class.

\begin{lemma}\label{lem:double}
Two different doubled classes $v\neq w$ of a $1$-system of non-separating curves satisfy $v\cdot w=1$.
\end{lemma}

\begin{proof}
Suppose $v\cdot w=0$, and let $a,a'$ be the curves of class $v$ and $b,b'$ those of class $w$. All pairs among them pair to $0$, so the four curves are pairwise disjoint. Their classes span a subspace of dimension $2$, so their complement has three components $R_1,R_2,R_3$.
No component is a disc or an annulus, because the curves are essential and pairwise non-isotopic, and no component has a single boundary curve, because the curves are non-separating. The components have $8$ boundary curves in total, and
\[
  -4=\chi(S)=\sum_k\bigl(2-2g(R_k)-b(R_k)\bigr)=6-2\sum_kg(R_k)-8,
\]
so the genera add up to $1$. A component with two boundary curves has positive genus, because it is not an annulus. This excludes the numbers of boundary curves $(2,2,4)$, and leaves $(2,3,3)$.

Consider the graph with a vertex for each component and an edge for each of the four curves, joining the components on its two sides. It is connected, and it has no bridge, because the curves are non-separating. Its degrees are $2,3,3$. The vertex of degree $2$ has no loop, as the graph is connected. If both of its edges went to the same vertex, the remaining vertex would carry a loop and a single further edge, which would be a bridge. So the graph is a triangle in which the edge between the two vertices of degree $3$ is doubled. Its only cut of two edges is the pair of edges at the vertex of degree $2$.
On the other hand $[a]+[a']=0$, so $a\cup a'$ is the common boundary of a union of components and its complement; that is, $\{a,a'\}$ is a cut of the graph. So is $\{b,b'\}$, and these are two different cuts of two edges. This is a contradiction.
\end{proof}

\begin{lemma}[{\cite[Proposition~5.1]{MRT14}}]\label{lem:count}
At most $2r+1$ non-zero vectors of a non-degenerate alternating space over $\FF$ of dimension $2r$ pairwise pair to $1$.
\end{lemma}

So a $1$-system of non-separating curves has at most $7$ doubled classes. If all its classes lie in a hyperplane $W=v^\perp$, $v\neq0$, it has at most $5$: the form on $W$ has radical spanned by $v$, so $W/\langle v\rangle$ is non-degenerate of dimension $4$; a doubled class $x\neq v$ and $x+v$ pair to $0$, so by Lemma~\ref{lem:double} the doubled classes other than $v$ map injectively to $W/\langle v\rangle$, with images that pairwise pair to $1$; and if $v$ itself is doubled, it is the only doubled class, since it pairs to $0$ with every class in $W$.

\begin{lemma}\label{lem:isotropic}
The set of classes of a $1$-system contains no set $L\setminus0$, where $L\subset V$ is a totally isotropic subspace of dimension $3$.
\end{lemma}

\begin{proof}
Curves with the $7$ classes of $L\setminus0$ would be $7$ pairwise disjoint, pairwise non-isotopic curves.
\end{proof}

\begin{lemma}\label{lem:sep}
If a $1$-system $X$ contains a separating curve, then $\lvert X\rvert\le 29$.
\end{lemma}

\begin{proof}
Let $s\in X$ be separating. Every curve of $X$ meets $s$ an even number of times, so it is disjoint from $s$. Hence the curves of $X$ lie in the two components $S_1$, $S_2$ of $S\setminus s$, of genus $1$ and $2$, and the classes of the non-separating curves lie in $H_1(S_1;\FF)\setminus0$ or in $H_1(S_2;\FF)\setminus0$. These are orthogonal subspaces of dimensions $2$ and $4$, so there are at most $3+15=18$ such classes. By Lemma~\ref{lem:two} each class carries at most two curves. By Lemma~\ref{lem:double} the doubled classes pairwise pair to $1$, so they lie in one of the two subspaces, and there are at most $5$ of them by Lemma~\ref{lem:count}. The separating curves of $X$ are pairwise disjoint, so there are at most $6$ of them. In total $\lvert X\rvert\le 18+5+6=29$.
\end{proof}

For a $1$-system $X$ we write $\Sigma(X)\subset V\setminus0$ for the set of classes of its non-separating curves and $D(X)$ for the number of doubled classes; if all curves are non-separating, $\lvert X\rvert=\lvert\Sigma(X)\rvert+D(X)$ by Lemma~\ref{lem:two}.

\begin{corollary}\label{cor:count}
Let $X$ be a $1$-system with $\lvert X\rvert\ge33$. Then all curves of $X$ are non-separating and $\lvert\Sigma(X)\rvert\ge\lvert X\rvert-7\ge26$. If $\Sigma(X)$ lies in a hyperplane, then $\lvert\Sigma(X)\rvert\ge\lvert X\rvert-5\ge28$.
\end{corollary}

\section{Filling bases and the finite model}\label{sec:model}

\subsection{Position of the curves}
Let $X$ be a $1$-system. Choose a hyperbolic metric on $S$ and represent each curve of $X$ by its geodesic. Distinct simple closed geodesics are transverse and in minimal position \cite[Corollary~1.9]{FM12}. After a small isotopy of the curves near the points where three or more of them meet, which changes no intersection number, no three curves pass through a common point. We fix such a \emph{realization} of $X$: any two of its curves $a,b$ meet in exactly $i(a,b)$ points.

\subsection{Ribbon types}
Let $B=(b_1,\dots,b_n)$ be an ordered set of oriented curves of $X$ that fills $S$, with connected intersection graph $H$. Their union $\Gamma$ is a $4$-valent graph whose vertices are the crossings. The \emph{ribbon type} $\tau$ of $B$ records, for each $b_k$, the cyclic order in which it meets the other curves of $B$, and for each crossing of $b_k$ and $b_l$, $k<l$, the sign $\hat\imath(b_k,b_l)=\pm1$.
The ribbon type determines the cyclic order of the four half-edges at each vertex of $\Gamma$, hence the faces of $\Gamma$ as polygons, and the pair $(S,B)$ up to an orientation-preserving homeomorphism carrying each $b_k$ to the curve of the same index with its orientation: $S$ is obtained from a regular neighbourhood of $\Gamma$ by gluing a disc to each boundary curve.
Reversing $b_k$ reverses its cyclic order and changes the signs of its crossings, so after reversing some of the curves the signs on the edges of a fixed spanning tree of $H$ are all $+1$. For a given graph $H$ on $n$ vertices there are finitely many such normalized ribbon types, and those that occur for filling bases of $S$ have Euler characteristic
\[
  \#\text{vertices}-\#\text{edges}+\#\text{faces}=-4 .
\]
We call these the ribbon types of genus $3$ with intersection graph $H$. The computer lists all of them (Section~\ref{sec:comp}).

\subsection{Candidates}
Fix a ribbon type $\tau$ of genus $3$ and the corresponding surface $S_\tau$ with curves $b_1,\dots,b_n$ and faces $F_1,\dots,F_p$. Each face is a polygon; its sides are edges of $\Gamma$, and an edge of $\Gamma$ is a side of two faces, or twice a side of one face.

A curve crossing an edge passes from a side of one face to the opposite side, a side of the adjacent face; we record the crossing by the side through which the curve leaves, and write $\bar s$ for the opposite side of $s$.

\begin{definition}
A \emph{candidate} is a cyclic sequence of sides $(s_1,\dots,s_k)$, $k\ge1$, such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item the edges of $s_1,\dots,s_k$ lie on pairwise different curves $b_l$;
\item for each $j$ the sides $\bar s_j$ and $s_{j+1}$ (indices modulo $k$) are different sides of one face; we call the pair a \emph{chord} of this face;
\item two chords in the same face are unlinked, that is, their endpoints do not alternate around the boundary of the polygon.
\end{enumerate}
A candidate is read up to cyclic rotation and up to reversal.
\end{definition}

Joining disjoint arcs in the faces, one for each chord, gives a simple closed curve, the \emph{realization} of the candidate; any two realizations are isotopic. Conversely, let $\gamma\in X\setminus B$. It meets each $b_l$ in at most one point and avoids the vertices of $\Gamma$, and it meets $\Gamma$, since a curve inside a disc is inessential. Its arcs in the faces have their endpoints on different sides (each side carries at most one point of $\gamma$), and they are disjoint. So the sequence of sides crossed by $\gamma$ is a candidate, the \emph{candidate of $\gamma$}, and $\gamma$ is a realization of it.

\emph{Corner moves.} If a chord joins two sides of a face that are consecutive at a vertex $x=b_k\cap b_l$, the realization can be pushed across $x$. It then crosses the other edges of $b_k$ and $b_l$ at $x$ instead, and the new sequence of sides describes an isotopic curve. We call the classes of the equivalence relation on candidates generated by these moves \emph{move classes}. All candidates in one move class have isotopic realizations; the converse is not used.

\emph{Push-offs.} Each $b_l$ has two push-offs, one on each side; each crosses the curves that meet $b_l$, once each, at the edges next to the crossings. Their sequences of sides are candidates. The move classes of push-offs are \emph{deleted}. If the push-offs of two different curves $b_k\neq b_l$ lie in one move class, then $b_k$ and $b_l$ are isotopic; such a ribbon type does not occur for a base $B\subset X$, and it is \emph{discarded}.

\emph{Compatibility.} Let $r$ and $s$ be candidates. An edge of $\Gamma$ crossed by both carries one endpoint of each; choose an order of the two endpoints along every such edge. With these orders, count the pairs of a chord of $r$ and a chord of $s$ in the same face whose four endpoints alternate around the face. Let $m(r,s)$ be the minimum of this count over all choices of orders. For move classes $u,v$ let $m(u,v)$ be the minimum of $m(r,s)$ over $r\in u$, $s\in v$.

\begin{definition}
For a ribbon type $\tau$ of genus $3$ that is not discarded, $G_\tau$ is the graph whose vertices are the move classes that are not deleted, with an edge between $u\neq v$ if $m(u,v)\le1$. It carries two labels: $m(u,v)$ for each pair, and for each vertex $u$ the set of curves $b_l$ crossed by the candidates in $u$ (it is the same for all of them).
\end{definition}

\subsection{The clique bound}

\begin{lemma}\label{lem:model}
Let $X$ be a $1$-system with a realization as above, and let $B\subset X$ be a filling set of $n$ curves with ribbon type $\tau$. Then $\tau$ is not discarded, and the map $u$ sending $\gamma\in X\setminus B$ to the move class of its candidate is injective, with image a clique of $G_\tau$. Moreover, for $\gamma,\delta\in X\setminus B$ and $b\in B$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $m(u(\gamma),u(\delta))=i(\gamma,\delta)$;
\item $b$ is in the label of $u(\gamma)$ if and only if $i(\gamma,b)=1$.
\end{enumerate}
In particular $\lvert X\rvert\le n+\omega(G_\tau)$, and the intersection graph of $X$ is determined by the intersection graph of $B$, the labels of $G_\tau$ and the clique $u(X\setminus B)$.
\end{lemma}

\begin{proof}
The curves of $B$ are pairwise non-isotopic, so $\tau$ is not discarded. A candidate of $\gamma\in X\setminus B$ does not lie in a deleted class, because $\gamma$ would then be isotopic to a curve of $B$. Two curves with the same move class are isotopic, so $u$ is injective on $X\setminus B$.

Let $\gamma,\delta\in X\setminus B$. Their actual points on the common edges give one choice of orders in the definition of $m$. With these orders, a pair of arcs of $\gamma$ and $\delta$ in one face whose endpoints alternate intersects, so $m(u(\gamma),u(\delta))\le\lvert\gamma\cap\delta\rvert=i(\gamma,\delta)\le 1$, and $u(X\setminus B)$ is a clique.
For (a), let $r\in u(\gamma)$, $s\in u(\delta)$ and fix orders on the common edges. Draw the chords of $r$ and $s$ as straight segments in convex models of the faces, with endpoints in the chosen orders. This gives transverse curves isotopic to $\gamma$ and $\delta$ that meet exactly in the alternating pairs. By \eqref{eq:parity} their number is congruent to $i(\gamma,\delta)$ modulo $2$. Hence $m(u(\gamma),u(\delta))\equiv i(\gamma,\delta)$, and with $0\le m\le i(\gamma,\delta)\le1$ this gives equality.
Statement (b) holds because $\gamma$ and $b$ meet in $i(\gamma,b)$ points.
\end{proof}

\section{Classes spanning the homology}\label{sec:span}

\begin{lemma}\label{lem:basis}
Let $\Sigma\subset V\setminus0$ span $V$ with $\lvert\Sigma\rvert>18$. Then $\Sigma$ contains a basis of $V$ whose non-orthogonality graph (an edge between $x,y$ if $x\cdot y=1$) is connected. The adjacency matrix of this graph is the Gram matrix of the basis, so it is non-singular over $\FF$.
\end{lemma}

\begin{proof}
Suppose $\Sigma=\Sigma_1\sqcup\Sigma_2$ with $\Sigma_1,\Sigma_2$ non-empty and orthogonal. Their spans $U_1,U_2$ are orthogonal and $U_1+U_2=V$, so $U_1\cap U_2$ lies in the radical of $V$, which is $0$. Hence $V=U_1\oplus U_2$ with both summands non-degenerate of positive even dimension, and $\lvert\Sigma\rvert\le(2^2-1)+(2^4-1)=18$. So no such splitting exists.
Now let $T\subset\Sigma$ be independent with connected graph and span $U\neq V$. If no element of $\Sigma\setminus U$ pairs to $1$ with an element of $\Sigma\cap U$, these two sets would split $\Sigma$. So some $y\in\Sigma\setminus U$ and $x\in\Sigma\cap U$ have $x\cdot y=1$; as $x$ is a sum of elements of $T$, $y$ pairs to $1$ with some element of $T$, and $T\cup\{y\}$ is independent with connected graph. Starting from one element and repeating gives the basis.
\end{proof}

Up to isomorphism there are $43$ connected graphs on six vertices whose adjacency matrix is non-singular over $\FF$. Consider the following four of them, on the vertices $0,\dots,5$ (Figure~\ref{fig:bases}):
\begin{itemize}
\item $A_6$, the path $0\,1\,2\,3\,4\,5$;
\item $E_6$, the tree with edges $01,12,23,34,25$;
\item $P$, with edges $01,02,03,05,14,23$ (a triangle $023$ with a path $014$ and a leaf $5$ at $0$);
\item $Q$, with edges $01,02,05,15,23,24,34$ (two triangles $015$ and $234$ joined by the edge $02$).
\end{itemize}

\begin{figure}[t]
\centering
\begin{tikzpicture}[every node/.style={circle,fill,inner sep=1.4pt},scale=0.8]
\begin{scope}
\foreach \i in {0,...,5} \node (a\i) at (\i*0.8,0) {};
\draw (a0)--(a1)--(a2)--(a3)--(a4)--(a5);
\node[draw=none,fill=none] at (2,-0.9) {$A_6$};
\end{scope}
\begin{scope}[xshift=5.3cm]
\foreach \i in {0,...,4} \node (e\i) at (\i*0.8,0) {};
\node (e5) at (1.6,0.8) {};
\draw (e0)--(e1)--(e2)--(e3)--(e4); \draw (e2)--(e5);
\node[draw=none,fill=none] at (1.6,-0.9) {$E_6$};
\end{scope}
\begin{scope}[xshift=11.2cm]
\node (p0) at (0,0) {}; \node (p2) at (0.8,0.6) {}; \node (p3) at (0.8,-0.6) {};
\node (p1) at (-0.8,0) {}; \node (p4) at (-1.6,0) {}; \node (p5) at (0,0.9) {};
\draw (p0)--(p2)--(p3)--(p0); \draw (p4)--(p1)--(p0)--(p5);
\node[draw=none,fill=none] at (-0.4,-0.9) {$P$};
\end{scope}
\begin{scope}[xshift=14.6cm]
\node (q0) at (0,0) {}; \node (q1) at (-0.7,0.6) {}; \node (q5) at (-0.7,-0.6) {};
\node (q2) at (0.9,0) {}; \node (q3) at (1.6,0.6) {}; \node (q4) at (1.6,-0.6) {};
\draw (q0)--(q1)--(q5)--(q0); \draw (q2)--(q3)--(q4)--(q2); \draw (q0)--(q2);
\node[draw=none,fill=none] at (0.45,-0.9) {$Q$};
\end{scope}
\begin{scope}[yshift=-3.6cm,xshift=7.0cm]
\node (d1) at (-0.9,0.5) {}; \node (d2) at (-0.9,-0.5) {}; \node (d0) at (0,0) {};
\node (d3) at (1.0,0) {}; \node (d4) at (2.0,0) {};
\node[fill=white,draw] (g) at (0.6,1.5) {};
\draw (d1)--(d0)--(d2); \draw (d0)--(d3)--(d4);
\draw[dashed] (g)--(d0); \draw[dashed] (g)--(d3); \draw[dashed] (g)--(d4); \draw[dashed] (g)--(d1); \draw[dashed] (g)--(d2);
\node[draw=none,fill=none] at (-1.25,0.5) {$a$}; \node[draw=none,fill=none] at (-1.25,-0.5) {$a'$};
\node[draw=none,fill=none] at (0.05,-0.4) {$c_2$}; \node[draw=none,fill=none] at (1.0,-0.4) {$c_3$}; \node[draw=none,fill=none] at (2.0,-0.4) {$c_4$};
\node[draw=none,fill=none] at (0.6,1.85) {$\gamma$};
\node[draw=none,fill=none] at (0.5,-1.1) {$D_5$ and a curve $\gamma$};
\end{scope}
\end{tikzpicture}
\caption{The intersection graphs of the filling bases. Top: the four graphs of Computation~\ref{lem:f2}. Bottom: the graph $D_5$ of Section~\ref{sec:hyper}; the curve $\gamma$ is joined to a non-empty set $U$ of its vertices that contains $a$ if and only if it contains $a'$.}
\label{fig:bases}
\end{figure}

\begin{computation}\label{lem:f2}
Let $H$ be one of the $43$ graphs, and let $e_0,\dots,e_5$ be a basis of $V$ with Gram matrix the adjacency matrix of $H$. Then every set $\Sigma\subset V\setminus0$ with $\{e_0,\dots,e_5\}\subset\Sigma$ and $\lvert\Sigma\rvert\ge26$ contains six vectors whose non-orthogonality graph is isomorphic to $A_6$, $E_6$, $P$ or $Q$.
\end{computation}

Two bases with the same Gram matrix differ by an element of $\Sp(V)$, so the basis in Computation~\ref{lem:f2} does not matter. Each of the four graphs has non-singular adjacency matrix, so the six vectors found are again a basis.

\begin{lemma}\label{lem:fill}
Let $B$ be a set of six curves of a $1$-system whose classes form a basis of $V$ and whose intersection graph is connected. Then $B$ fills $S$.
\end{lemma}

\begin{proof}
Let $N$ be a regular neighbourhood of the union of $B$; it is connected. Let $R$ be a component of $S\setminus N$. A curve in $R$ is disjoint from $B$, so its class is orthogonal to a basis and is $0$, and the curve is separating. If $R$ has positive genus, it contains a curve that is non-separating in $R$, hence in $S$. If $R$ has two or more boundary curves, one of them, $c$, is non-separating in $S$: a path from one side of $c$ through $R$ to another boundary curve of $R$, and then through the connected $N$ back to the other side of $c$, crosses $c$ once. So $R$ is a disc.
\end{proof}

\begin{proposition}\label{prop:span}
Let $X$ be a $1$-system with $\lvert X\rvert\ge33$ whose classes span $V$. Then $X$ contains a filling set $B$ of six curves with intersection graph $A_6$, $E_6$, $P$ or $Q$.
\end{proposition}

\begin{proof}
By Corollary~\ref{cor:count}, $\lvert\Sigma(X)\rvert\ge26$. By Lemma~\ref{lem:basis} and Computation~\ref{lem:f2}, $\Sigma(X)$ contains six classes forming a basis whose graph is one of the four. Choose a curve of $X$ in each class. By \eqref{eq:parity} their intersection graph is the non-orthogonality graph of the classes, which is connected, and they fill by Lemma~\ref{lem:fill}.
\end{proof}

\section{Classes in a hyperplane}\label{sec:hyper}

In this section $X$ is a $1$-system with $\lvert X\rvert\ge33$ whose classes do not span $V$. As $\lvert\Sigma(X)\rvert\ge26>15$, they span a hyperplane $W=v^\perp$ with $v\neq0$, and $\lvert\Sigma(X)\rvert\ge28$ by Corollary~\ref{cor:count}. The quotient $\overline W=W/\langle v\rangle$ is a non-degenerate space of dimension $4$, with $15$ non-zero points and $15$ totally isotropic planes; each non-zero point lies on three of these planes.

\begin{lemma}\label{lem:radical}
Let $Y$ be a $1$-system whose classes lie in $W$ and include $v$. Then $Y$ has at most $26$ distinct classes.
\end{lemma}

\begin{proof}
The preimage in $W$ of a totally isotropic plane of $\overline W$ is a totally isotropic subspace of dimension $3$ that contains $v$. By Lemma~\ref{lem:isotropic}, one of its elements, other than $0$ and $v$, is not a class of $Y$, and this element maps to a non-zero point of the plane. So the images of the missing elements meet all $15$ planes. Since each point lies on three planes, at least five different points, and hence at least five elements of $W\setminus0$, are missing. So $Y$ has at most $31-5=26$ classes.
\end{proof}

By Lemma~\ref{lem:radical}, $v\notin\Sigma(X)$. So $\Sigma(X)\subset W\setminus\{0,v\}$, a set of $30$ elements of which at most two are missing. Each non-zero point of $\overline W$ has the two lifts $x$ and $x+v$ in $W\setminus\{0,v\}$.

\begin{lemma}\label{lem:path}
There are points $p_1,p_2,p_3,p_4$ of $\overline W$ with $p_k\cdot p_{k+1}=1$ and $p_k\cdot p_l=0$ for $\lvert k-l\rvert\ge2$, such that both lifts of $p_1$ and at least one lift of each of $p_2,p_3,p_4$ lie in $\Sigma(X)$.
\end{lemma}

\begin{proof}
Paths $p_1,\dots,p_4$ exist, and $\Sp(\overline W)$ is transitive on non-zero points. If the missing elements have different images, or there are fewer than two, every point has a lift in $\Sigma(X)$, and we choose $p_1$ different from the images of the missing elements. If the two missing elements have the same image $q$, we choose a path with $p_1+p_2=q$; then $q\notin\{p_1,\dots,p_4\}$, because $q$ pairs to $1$ with $p_1$ and with $p_2$, while $p_3$ and $p_4$ each pair to $0$ with one of them.
\end{proof}

Choose curves $a,a'\in X$ with the two classes $x,x+v$ over $p_1$, and $c_2,c_3,c_4\in X$ with classes over $p_2,p_3,p_4$. Since $v$ pairs to $0$ with $W$, the classes pair as their images do, so by \eqref{eq:parity} the intersection graph of these five curves is the tree $D_5$ of Figure~\ref{fig:bases}: $c_2$ meets $a$, $a'$ and $c_3$, and $c_3$ meets $c_4$.

\begin{lemma}\label{lem:annulus}
Let $N$ be a regular neighbourhood of $a\cup a'\cup c_2\cup c_3\cup c_4$. Then $S\setminus N$ is an open annulus whose core $c$ has class $v$.
\end{lemma}

\begin{proof}
The union of the five curves is a graph with $4$ vertices and $8$ edges, so $\chi(N)=-4$ and $H_1(N;\FF)$ has dimension $5$. Their classes $x,x+v$ and the lifts of $p_2,p_3,p_4$ are independent in $V$, because $p_1,\dots,p_4$ are independent in $\overline W$ (the Gram matrix of a path of length $4$ is non-singular) and $v=x+(x+v)$. So the five curves form a basis of $H_1(N;\FF)$, and $H_1(N;\FF)\to V$ is injective, with image $W$. The intersection form on $H_1(N;\FF)$ therefore has rank $4$, so $N$ has genus $2$ and, by $\chi(N)=-4$, two boundary curves. The class of a boundary curve lies in the radical of the form on $H_1(N;\FF)$, which maps onto the radical $\langle v\rangle$ of $W$; it is not $0$ in $H_1(N;\FF)$, because $N$ has genus $2$ and two boundary curves. So both boundary curves have class $v\neq0$ in $V$ and are non-separating in $S$. Then $S\setminus N$ is connected (a component with one boundary curve would make that curve separating), it has two boundary curves and $\chi=\chi(S)-\chi(N)=0$, so it is an annulus. Its core is isotopic to the boundary curves, of class $v$.
\end{proof}

\begin{lemma}\label{lem:crossing}
Some $\gamma\in X$ satisfies $i(\gamma,c)>0$. For every such $\gamma$, the six curves $B=\{a,a',c_2,c_3,c_4,\gamma\}$ fill $S$. The intersection graph of $B$ is $D_5$ together with $\gamma$ joined to a non-empty set $U$ of the other five curves, with $a\in U$ if and only if $a'\in U$. There are $15$ such sets $U$.
\end{lemma}

\begin{proof}
The curve $c$ is not in $X$, because $v\notin\Sigma(X)$. If every curve of $X$ had intersection number $0$ with $c$, then $X\cup\{c\}$ would be a $1$-system whose classes lie in $W$, include $v$, and number at least $1+28>26$, contradicting Lemma~\ref{lem:radical}.
Let $\gamma\in X$ with $i(\gamma,c)>0$, in a realization of $X$, and let $\Gamma$ be the union of the five curves. Cutting $S$ along $\Gamma$ gives a compact annulus $\hat A$, homeomorphic to $S\setminus N$, whose interior is $S\setminus\Gamma$, and $\gamma$ gives disjoint arcs in $\hat A$ with endpoints on $\partial\hat A$. An arc with both endpoints on the same boundary curve of $\hat A$ cuts off a disc that meets $\partial\hat A$ in an arc of that curve. If all arcs were of this kind, the complement of these discs would still be an annulus with core isotopic to $c$ and disjoint from $\gamma$, and $i(\gamma,c)$ would be $0$. So some arc of $\gamma$ joins the two boundary curves of $\hat A$. Cutting $\hat A$ along it leaves a disc, and cutting discs along further disjoint arcs leaves discs. So $S\setminus(\Gamma\cup\gamma)$ is a union of open discs, and $B$ fills.
Since $[\gamma]\cdot v=0$, $\gamma$ meets $a$ if and only if it meets $a'$. It meets at least one curve of $B$, because $B$ fills. The sets $U$ are the non-empty unions of some of $\{c_2\},\{c_3\},\{c_4\},\{a,a'\}$, and there are $2^4-1=15$ of them.
\end{proof}

\section{Proof of Theorem \ref{thm:main}}\label{sec:proof}

Let $\cT$ be the set of ribbon types of genus $3$, not discarded, whose intersection graph is $A_6$, $E_6$, $P$ or $Q$, or one of the $15$ graphs of Lemma~\ref{lem:crossing}.

\begin{computation}\label{comp:types}
The set $\cT$ has $1177$ elements: $1$, $2$, $12$ and $16$ ribbon types for $A_6$, $E_6$, $P$ and $Q$, none of which is discarded, and $1146$ types for the $15$ graphs of Lemma~\ref{lem:crossing}, which have $1562$ ribbon types of genus $3$, $416$ of them discarded. For every $\tau\in\cT$, $\omega(G_\tau)\le27$; equality holds for $287$ types, among them all $31$ types of the first four graphs. The graphs $G_\tau$ have at most $1218$ vertices.
\end{computation}

\begin{proposition}\label{prop:base}
Every $1$-system $X$ on $S$ with $\lvert X\rvert\ge33$ contains a filling set $B$ of six curves whose ribbon type $\tau$, for suitable orientations and order, lies in $\cT$; then $X\setminus B$ is mapped injectively onto a clique of $G_\tau$ as in Lemma~\ref{lem:model}.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:span} if the classes of $X$ span $V$, and by Lemma~\ref{lem:crossing} otherwise, $X$ contains a filling set $B$ of six curves with one of the intersection graphs in the definition of $\cT$. Its ribbon type, normalized as in Section~\ref{sec:model}, has genus $3$ and is not discarded by Lemma~\ref{lem:model}, so it lies in $\cT$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $X$ be a $1$-system with $\lvert X\rvert\ge34$. By Proposition~\ref{prop:base}, Lemma~\ref{lem:model} and Computation~\ref{comp:types}, $\lvert X\rvert\le6+27=33$, a contradiction. So $N(1,3)\le33$. A $1$-system with $33$ curves is given by Zhai \cite[Theorem~2.2]{Zha25}, and also by the certificate of Section~\ref{sec:unique}.
\end{proof}

\section{Uniqueness and symmetries}\label{sec:unique}

\subsection{An explicit system}
Let $X_0$ be the arrangement of $33$ oriented curves given in the archive (Section~\ref{sec:comp}) by the cyclic order of its crossings along each curve and the sign $\pm1$ of each crossing. Each pair of curves crosses at most once. Gluing discs to the faces of the ribbon graph gives a connected closed oriented surface with $252$ vertices, $504$ edges and $248$ faces, so of genus $3$; we identify it with $S$. Every curve crosses some other curve once, so it is essential and non-separating, and two curves meeting at most once are in minimal position, so the crossings are the intersection numbers. The $33$ curves cross pairwise different sets of curves, so they are pairwise non-isotopic. So $X_0$ is a $1$-system with $33$ curves. These properties are checked from the data file by a program (Section~\ref{sec:comp}, item (6)).

\subsection{Chains}
Let $a_1,\dots,a_6$ be the oriented chain of the single ribbon type of $A_6$, on the surface of this type, which we identify with $S$, and write $G_{A_6}$ for the graph of this type. A \emph{framed chain} $\varphi$ of a $1$-system $Y$ is a chain $c_1,\dots,c_6$ of curves of $Y$ together with orientations such that $\hat\imath(c_k,c_{k+1})=\hat\imath(a_k,a_{k+1})$ for $k=1,\dots,5$. Each chain has exactly two framings, determined by the orientation of $c_1$.

\begin{lemma}\label{lem:frame}
For every framed chain $\varphi$ there is a mapping class $h_\varphi\in\Mod(S)$ carrying $c_k$ to $a_k$ with orientation for all $k$, and it is unique.
\end{lemma}

\begin{proof}
A regular neighbourhood of a chain of length $6$ has Euler characteristic $-5$ and intersection form of rank $6$, so it has genus $3$ and one boundary curve, and the chain fills. The ribbon type of the framed chain is that of $a_1,\dots,a_6$, since each curve has at most two crossings and the signs agree, so a homeomorphism exists. For uniqueness, let $f\in\Mod(S)$ fix each $c_k$ with its orientation. The chain is a filling set of curves in pairwise minimal position, pairwise non-isotopic, no three of them pairwise intersecting. By the Alexander method \cite[Proposition~2.8]{FM12}, $f$ is represented by a homeomorphism preserving the union of the chain and inducing an automorphism of it as a graph; this automorphism fixes the vertices $c_k\cap c_{k+1}$ and, as the orientations are preserved, every edge with its orientation. By the same proposition $f=1$.
\end{proof}

\begin{lemma}\label{lem:inj}
Let $Y$ be a $1$-system of $33$ curves containing $a_1,\dots,a_6$. Then $u(Y\setminus\{a_1,\dots,a_6\})$, computed from any realization of $Y$, is a clique of size $27$ in $G_{A_6}$, and it determines $Y$.
\end{lemma}

\begin{proof}
The first statement is Lemma~\ref{lem:model}. If two such systems $Y,Y'$ give the same clique, every curve of $Y\setminus\{a_k\}$ has the same move class as a curve of $Y'\setminus\{a_k\}$, and so is isotopic to it.
\end{proof}

\begin{computation}\label{comp:unique}
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $\tau\in\cT$ and every clique $K$ of size $27$ in $G_\tau$, the graph on $B\cup K$ defined by the intersection graph of the base and the labels of $G_\tau$ contains an induced path on six vertices. There are $25\,660$ such cliques, in $287$ types.
\item The graph $G_{A_6}$ has exactly $3056$ cliques of size $27$.
\item $X_0$ has $36\,672$ chains of length $6$ (ordered). For each of them, with the framing in which $c_1$ keeps its orientation in $X_0$, the arrangement $X_0$ gives candidates in the model of $A_6$ for the other $27$ curves. They all lie in vertices of $G_{A_6}$, and the resulting sets of vertices are exactly the $3056$ cliques of (ii).
\end{enumerate}
\end{computation}

In (iii) the candidates of a curve are read off from the arrangement after identifying the framed chain with $a_1,\dots,a_6$; the result is $u(h_\varphi(X_0)\setminus\{a_k\})$ for a realization of $h_\varphi(X_0)$.

\begin{proof}[Proof of the first statement of Theorem~\ref{thm:unique}]
Let $X$ be a $1$-system with $33$ curves. By Proposition~\ref{prop:base}, $X\setminus B$ is a clique of size $27$ in $G_\tau$ for some $\tau\in\cT$, and by Lemma~\ref{lem:model} the graph in Computation~\ref{comp:unique}(i) is the intersection graph of $X$. So $X$ contains a chain of length $6$. Frame it as $\varphi$. Then $h_\varphi(X)$ contains $a_1,\dots,a_6$, and by Lemma~\ref{lem:inj} and Computation~\ref{comp:unique}(ii),(iii) its clique is that of $h_\psi(X_0)$ for a framed chain $\psi$ of $X_0$. By Lemma~\ref{lem:inj}, $h_\varphi(X)=h_\psi(X_0)$, so $X=h_\varphi^{-1}h_\psi(X_0)$.
\end{proof}

\subsection{The stabilizer}
Let $\Stab(X_0)=\{f\in\Mod(S): f(X_0)=X_0\}$. An element $f$ induces a permutation $\pi_f$ of $X_0$ and signs $e_f\in\{\pm1\}^{X_0}$, where $f$ carries the oriented curve $\gamma$ to $\pi_f(\gamma)$ with orientation multiplied by $e_f(\gamma)$; this is well defined because a non-separating curve is not isotopic to its reverse. Since $f$ preserves orientation, intersection numbers and algebraic intersection numbers,
\begin{equation}\label{eq:signed}
  i(\pi\gamma,\pi\delta)=i(\gamma,\delta),\qquad \hat\imath(\pi\gamma,\pi\delta)=e(\gamma)e(\delta)\,\hat\imath(\gamma,\delta)\qquad(\gamma,\delta\in X_0)
\end{equation}
for $(\pi,e)=(\pi_f,e_f)$. The pairs $(\pi,e)$ of a permutation of $X_0$ and signs that satisfy \eqref{eq:signed} form a group $\Omega$ under composition. It contains $(1,-1)$, the reversal of all curves. The map $f\mapsto(\pi_f,e_f)$ is a homomorphism $\Stab(X_0)\to\Omega$.

\begin{computation}\label{comp:stab}
$\Omega$ has $48$ elements. Their permutations form a group $\Pi$ of order $24$, and each $\pi\in\Pi$ occurs with exactly two sign vectors $e$ and $-e$. The group $\Pi$ acts faithfully by conjugation on its four subgroups of order $3$, so $\Pi\cong S_4$. Its orbits on $X_0$ have sizes $3$, $6$, $12$, $12$, and the curves in the orbit of size $6$ are pairwise disjoint.
\end{computation}

\begin{lemma}\label{lem:hyperelliptic}
The element $(1,-1)$ of $\Omega$ is not in the image of $\Stab(X_0)$.
\end{lemma}

\begin{proof}
Suppose $f\in\Stab(X_0)$ fixes every curve of $X_0$ and reverses its orientation. Let $c_1,\dots,c_6$ be a chain in $X_0$. There is an orientation-preserving involution $\iota$ of $S$, the hyperelliptic involution, with $\iota(c_k)=c_k$ reversing orientation for all $k$: by Lemma~\ref{lem:frame} we may take $S$ embedded in $\mathbb R^3$ symmetrically about an axis, with the chain arranged along the axis so that each $c_k$ meets it in two points, and $\iota$ is the rotation by $\pi$ about the axis. It has $8$ fixed points, and $S/\iota$ is a sphere. By Lemma~\ref{lem:frame}, applied to $\iota^{-1}f$, $f$ is the class of $\iota$. The classes of the chain span a sublattice of $H_1(S;\ZZ)$ of full rank on which the intersection form has determinant $\pm1$; as the form on $H_1(S;\ZZ)$ is unimodular, they form a basis, and $\iota$ acts on $H_1(S;\ZZ)$ as $-1$.

Give $S$ the hyperbolic metric lifted from a hyperbolic structure on the sphere $S/\iota$ with cone angle $\pi$ at the $8$ branch points; then $\iota$ is an isometry. For $\gamma\in X_0$, the geodesic $\gamma^*$ in its class satisfies $\iota(\gamma^*)=\gamma^*$, as $\iota(\gamma)$ is isotopic to $\gamma$. Since $\iota$ acts as $-1$ on $H_1(S;\ZZ)$ and $[\gamma^*]\neq0$, $\iota$ reverses the orientation of $\gamma^*$, so it acts on $\gamma^*$ as a reflection with two fixed points, which are fixed points of $\iota$. Hence $\gamma^*$ maps to an embedded arc $\alpha_\gamma$ in $S/\iota$ joining two different branch points, with interior disjoint from the branch points.
For $\gamma\neq\delta$ in $X_0$, the geodesics meet in $i(\gamma,\delta)\le1$ points. An interior intersection point of $\alpha_\gamma$ and $\alpha_\delta$ would lift to two points of $\gamma^*\cap\delta^*$, and two common endpoints would give two fixed points in $\gamma^*\cap\delta^*$. So the $33$ arcs form a simple graph embedded in the sphere with at most $8$ vertices. Such a graph has at most $3\cdot8-6=18$ edges, a contradiction.
\end{proof}

Malestein, Rivin and Theran use the same passage to arcs in the quotient sphere to prove $N(1,2)=12$ \cite[Section~2]{MRT14}.

\begin{proof}[Proof of the second statement of Theorem~\ref{thm:unique}]
By the first statement it suffices to consider $X_0$.

\emph{Upper bound.} If $f\in\Stab(X_0)$ maps to $(1,1)$, it fixes a chain of $X_0$ with its orientations, and $f=1$ by Lemma~\ref{lem:frame}. So $\Stab(X_0)\to\Omega$ is injective. If the image contained $(\pi,e)$ and $(\pi,-e)$, it would contain their quotient $(1,-1)$, which is excluded by Lemma~\ref{lem:hyperelliptic}. By Computation~\ref{comp:stab}, $\lvert\Stab(X_0)\rvert\le24$, and the projection to $\Pi$ is injective on the image.

\emph{Lower bound.} Let $\Phi$ be the set of framed chains of $X_0$; $\lvert\Phi\rvert=2\cdot36\,672$ by Computation~\ref{comp:unique}(iii). The group $\Stab(X_0)$ acts on $\Phi$, freely by Lemma~\ref{lem:frame}. Two framed chains $\varphi,\psi$ lie in the same orbit if and only if $h_\varphi(X_0)=h_\psi(X_0)$: if $g\varphi=\psi$ with $g\in\Stab(X_0)$, then $h_\psi g=h_\varphi$ by uniqueness in Lemma~\ref{lem:frame}, and conversely $h_\psi^{-1}h_\varphi$ maps $X_0$ to itself and $\varphi$ to $\psi$. The systems $h_\varphi(X_0)$ contain $a_1,\dots,a_6$, so by Lemma~\ref{lem:inj} and Computation~\ref{comp:unique}(ii) there are at most $3056$ of them. Hence
\[
  \lvert\Stab(X_0)\rvert=\frac{\lvert\Phi\rvert}{\#\text{orbits}}\ge\frac{2\cdot36\,672}{3056}=24 .
\]
So $\lvert\Stab(X_0)\rvert=24$, and the projection identifies $\Stab(X_0)$ with $\Pi\cong S_4$ and its action on $X_0$ with that of $\Pi$. The orbits are those of Computation~\ref{comp:stab}.
\end{proof}

As a consequence, the systems $h_\varphi(X_0)$ are $3056$ different systems, so by Computation~\ref{comp:unique}(iii) and Lemma~\ref{lem:inj} the map $Y\mapsto u(Y\setminus\{a_k\})$ is a bijection from the $1$-systems of $33$ curves containing $a_1,\dots,a_6$ onto the cliques of size $27$ in $G_{A_6}$.

\section{Computations}\label{sec:comp}

The programs and data are archived at \url{https://doi.org/10.5281/zenodo.25945762}. They are written in C++ and in Python using only its standard library; the computations used in the proof are exact, with integers and finite sets. Floating point is used only by the geometric test (10) below and by the search that found $X_0$ in (6), and the proof uses neither. The file \code{README.md} lists the commands, and \code{reproduce.sh} runs all of the following steps, compares each result with the value stated here and reports every step as passed or failed. The whole run takes about five minutes on one core.

\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Ribbon types and candidates} (\code{ribbon.py}, \code{base.py}). For a given intersection graph, all cyclic orders and all signs off a spanning tree are enumerated, the faces are traced, and the types of Euler characteristic $-4$ are kept. For each, the candidates are enumerated by depth-first search over chords and written out together with the push-offs of the base curves.
\item \emph{Move classes and compatibility} (\code{graph.cpp}). Corner moves are applied to every candidate and the move classes are formed; in all types every corner move of a candidate leads to a candidate. Push-off classes are deleted, and a type is discarded if push-offs of two base curves share a class. The value $m(u,v)$ is computed by trying all orders on the common edges. For $A_6$ there are $3584$ candidates in $1218$ move classes.
\item \emph{Clique numbers} (\code{clique.cpp}, a branch-and-bound search with colouring bounds) for Computation~\ref{comp:types}.
\item \emph{The step in $\FF^6$} (\code{f2b.cpp}). For each of the $43$ graphs, a search over the sets $\Sigma$ in Computation~\ref{lem:f2} that adds one vector at a time and keeps only sets without the four patterns shows that no such set reaches $26$ elements.
\item \emph{Maximum cliques and chains} (\code{allcl.cpp}, \code{maxA6.cpp}) for Computation~\ref{comp:unique}(i),(ii).
\item \emph{The system $X_0$} (\code{check_cert.py}, \code{unique.py}). The first script checks the arrangement in Section~\ref{sec:unique} from the data file alone. The second rewrites $X_0$ in the model of each ordered chain and looks up the move classes, for Computation~\ref{comp:unique}(iii). The arrangement was found by realizing one clique of $G_{A_6}$ by geodesics in floating point (\code{find_cert.py}); this is not used in the proof.
\item \emph{Symmetries} (\code{stabilizer.py}). A backtracking search lists all pairs $(\pi,e)$ with \eqref{eq:signed} for Computation~\ref{comp:stab}, and counts the chains of $X_0$.
\end{enumerate}

The following checks of the programs are part of the replay.
\begin{enumerate}[label=\textup{(\arabic*)},resume]
\item \emph{Second implementations.} A second clique program with a different algorithm (\code{clique2.cpp}, the method of \"Osterg\aa rd \cite{Ost02}) gives the same clique numbers for all $1177$ types. A second program for the step in $\FF^6$ (\code{f2c.cpp}) lists all $2\,358\,720$ copies of the four patterns in $V\setminus0$ and searches for sets avoiding all of them by branching on hitting sets; it finds none of size $26$. The candidates of $A_6$, $E_6$ and the first eight types of $P$ and of $Q$ were enumerated again without pruning (\code{naive.py}), with the same result.
\item \emph{Known values.} The same programs give $3$ for the torus (base: two curves meeting once) and $12$ for genus $2$ for every ribbon type of four different bases, the value of \cite[Theorem~1.3]{MRT14}.
\item \emph{Geometry.} For every type in $\cT$, each vertex of $G_\tau$ is realized by a closed geodesic for a hyperbolic metric on $S_\tau$ obtained from a circle pattern, and the intersection numbers of all $25\,312\,157$ pairs are counted in floating point (\code{hyp2.cpp}). Every count is an integer, the curves are simple and pairwise non-isotopic, and every label $m(u,v)\le1$ agrees with the count, while labels $m(u,v)\ge2$ correspond to counts $\ge2$.
\end{enumerate}

A second script, \code{controls.sh}, runs negative controls that must fail. Without the pattern $Q$, the step in $\FF^6$ leaves a set of $27$ classes. Without $P$ and $Q$ it fails for the $27$ non-zero singular vectors of an elliptic quadratic form on $V$ together with one more vector, a set of $28$ classes that spans $V$; this is checked directly. If the push-offs are not deleted, the clique number of $G_{A_6}$ becomes $39$, because the twelve push-offs, two for each base curve, come back. If the discarded types are kept, cliques of size $28$ appear. A vertex compatible with a maximum clique, planted in $G_{A_6}$, raises the clique number to $28$ in both clique programs. The geometric test reports a single corrupted label, and the exact check rejects the arrangement $X_0$ after the sign of one crossing is reversed.

The proof relies on the correctness of the programs in (1)--(7) other than \code{find_cert.py}, of the C++ compiler and of the Python interpreter.

\section*{AI declaration}
The author chose the problem, set the target statement and the standards of verification, and directed the work, which made substantial use of AI systems for developing the proofs and code, independent review, literature search and drafting. All computations in the proof are exact, with integers and finite sets; the step in $\FF^6$ and the clique numbers are each computed by two independent programs, and everything can be replayed from the archived code (Section~\ref{sec:comp}). The author takes full responsibility for the content of this paper.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}